\documentclass[11pt]{amsart}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathrsfs}
\usepackage[a4paper,margin=2.8cm]{geometry}
\usepackage{enumitem}
\setlist[enumerate,1]{align=left,leftmargin=2.9em,labelwidth=2.4em,
  labelsep=.5em,itemindent=0pt,listparindent=0pt}
\usepackage{fancyvrb}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}

\DeclareUnicodeCharacter{00AC}{\ensuremath{\neg}}
\DeclareUnicodeCharacter{00B9}{\ensuremath{{}^{1}}}
\DeclareUnicodeCharacter{00D7}{\ensuremath{\times}}
\DeclareUnicodeCharacter{02E3}{\ensuremath{{}^{\times}}}
\DeclareUnicodeCharacter{03C0}{\ensuremath{\pi}}
\DeclareUnicodeCharacter{03C3}{\ensuremath{\sigma}}
\DeclareUnicodeCharacter{03C4}{\ensuremath{\tau}}
\DeclareUnicodeCharacter{03D6}{\ensuremath{\varpi}}
\DeclareUnicodeCharacter{207B}{\ensuremath{{}^{-}}}
\DeclareUnicodeCharacter{2080}{\ensuremath{{}_{0}}}
\DeclareUnicodeCharacter{2090}{\ensuremath{{}_{a}}}
\DeclareUnicodeCharacter{2115}{\ensuremath{\mathbb{N}}}
\DeclareUnicodeCharacter{211D}{\ensuremath{\mathbb{R}}}
\DeclareUnicodeCharacter{2124}{\ensuremath{\mathbb{Z}}}
\DeclareUnicodeCharacter{2192}{\ensuremath{\to}}
\DeclareUnicodeCharacter{2194}{\ensuremath{\leftrightarrow}}
\DeclareUnicodeCharacter{2200}{\ensuremath{\forall}}
\DeclareUnicodeCharacter{2203}{\ensuremath{\exists}}
\DeclareUnicodeCharacter{2208}{\ensuremath{\in}}
\DeclareUnicodeCharacter{2209}{\ensuremath{\notin}}
\DeclareUnicodeCharacter{220F}{\ensuremath{\prod}}
\DeclareUnicodeCharacter{2227}{\ensuremath{\wedge}}
\DeclareUnicodeCharacter{2229}{\ensuremath{\cap}}
\DeclareUnicodeCharacter{222A}{\ensuremath{\cup}}
\DeclareUnicodeCharacter{2260}{\ensuremath{\neq}}
\DeclareUnicodeCharacter{2264}{\ensuremath{\leq}}
\DeclareUnicodeCharacter{2295}{\ensuremath{\oplus}}
\DeclareUnicodeCharacter{27E8}{\ensuremath{\langle}}
\DeclareUnicodeCharacter{27E9}{\ensuremath{\rangle}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem*{thmL}{Theorem L}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\cO}{\mathcal{O}}
\newcommand{\fX}{\mathfrak{X}}
\newcommand{\fY}{\mathfrak{Y}}
\newcommand{\fZ}{\mathfrak{Z}}
\newcommand{\fB}{\mathfrak{B}}
\newcommand{\fM}{\mathfrak{M}}
\newcommand{\fU}{\mathfrak{U}}
\newcommand{\fV}{\mathfrak{V}}
\newcommand{\fW}{\mathfrak{W}}
\newcommand{\fT}{\mathfrak{T}}
\newcommand{\fa}{\mathfrak{a}}
\newcommand{\fb}{\mathfrak{b}}
\newcommand{\fc}{\mathfrak{c}}
\newcommand{\fm}{\mathfrak{m}}
\newcommand{\fn}{\mathfrak{n}}
\newcommand{\fp}{\mathfrak{p}}
\newcommand{\cI}{\mathcal{I}}

\newcommand{\cM}{\mathcal{M}}
\newcommand{\sB}{\mathscr{B}}
\newcommand{\bF}{\mathbf{F}}
\newcommand{\NN}{\mathbb{N}}
\newcommand{\ZZ}{\mathbb{Z}}
\newcommand{\QQ}{\mathbb{Q}}
\newcommand{\RR}{\mathbb{R}}
\newcommand{\FF}{\mathbb{F}}

\newcommand{\nbl}{\operatorname{nbl}}
\newcommand{\Bl}{\operatorname{Bl}}
\newcommand{\Spf}{\operatorname{Spf}}
\newcommand{\Spec}{\operatorname{Spec}}
\newcommand{\Frac}{\operatorname{Frac}}
\newcommand{\Aff}{\operatorname{Aff}}
\newcommand{\spm}{\operatorname{sp}}
\newcommand{\Int}{\operatorname{Int}}
\newcommand{\Tor}{\operatorname{Tor}}

\newcommand{\trop}{\operatorname{trop}}
\newcommand{\ic}[1]{\overline{#1}}
\newcommand{\vp}{\varpi}
\newcommand{\lean}[1]{\texttt{#1}}

\title[Semistable formal models of smooth rigid spaces]{Semistable formal
models of smooth rigid spaces}
\author{Julian Quast}
\date{December 2026}

\begin{document}

\begin{abstract}
Let $K$ be a complete discretely valued field of residue characteristic $p>0$
and $C$ the completion of an algebraic closure of $K$. Assuming one statement
about ideals on models over the ring of integers of the algebraic closure,
taken from the Lean development \emph{Resolution} posted by Bhatt and
Koll\'ar, we show that a smooth quasi-compact separated rigid space over $C$
has a strictly semistable formal model dominating any given formal model,
provided that it is locally algebraizable: every point of its Berkovich space
has a neighbourhood which is the generic fibre of the completion of a flat
scheme of finite type with smooth generic fibre. This includes smooth affinoid
spaces, smooth proper spaces and their quasi-compact open subspaces. Over a finite extension $F$ of $K$
the same holds after a finite extension of $F$.
\end{abstract}

\maketitle

\section{Introduction}

Let $K$ be a complete discretely valued field whose residue field has
characteristic $p>0$; the residue field need not be perfect, and $K$ has
characteristic $0$ or $p$. Let $\ic K$ be an algebraic closure of $K$ and $C$
its completion. Throughout, $F$ denotes either a finite extension of $K$ inside
$\ic K$ or the field $C$, with ring of integers $\cO_F$, maximal ideal $\fm_F$
and residue field $\kappa_F$. All rigid spaces are quasi-compact and
separated, and \emph{smooth} means smooth over the base field. The Berkovich
space of a rigid space $X$ is denoted by $[X]$.

\begin{definition}\label{def:sst}
An admissible formal $\cO_F$-scheme is \emph{strictly semistable} if every
point has an open neighbourhood which is \'etale over
$\Spf\cO_F\langle T_0,\dots,T_n\rangle/(T_0\cdots T_r-c)$ for some
$0\le r\le n$ and some non-zero $c\in\fm_F$, which is a uniformizer if
$F\ne C$.
\end{definition}

\begin{definition}\label{def:alg}
A rigid space $W$ over $C$ is \emph{algebraizable} if it is isomorphic to the
generic fibre of the formal completion of $U\otimes_{\cO_L}\cO_C$ along its
special fibre, for a finite extension $L$ of $K$ inside $\ic K$ and a
separated flat $\cO_L$-scheme of finite type $U$ with smooth generic fibre. A
rigid space $X$ over $C$ is \emph{locally algebraizable} if every point of
$[X]$ has a neighbourhood of the form $[W]$ for an algebraizable open
subspace $W\subset X$.
\end{definition}

\begin{theorem}\label{thm:main}
Assume Theorem~\textup{L} of Section~\textup{\ref{sec:lean}}. Let $X$ be a
rigid space over $F$ such that $X_C$ is locally algebraizable, and $\fX_0$ a
formal model of $X$ over $\cO_F$. Then there are a finite extension $F'/F$,
with $F'=F$ if $F=C$, and a strictly semistable formal model of $X_{F'}$ over
$\cO_{F'}$ which admits a morphism of models to
$\fX_0\,\widehat\otimes_{\cO_F}\cO_{F'}$.
\end{theorem}

\begin{proposition}\label{prop:examples}
Let $X$ be a smooth rigid space over $F$. Then $X_C$ is locally algebraizable
in each of the following cases:
\begin{enumerate}[label=\textup{(\alph*)}]
\item every point of $[X]$ has a neighbourhood of the form $[W]$ for an
affinoid open subspace $W\subset X$, for instance $X$ is affinoid;
\item $X$ is proper;
\item $X$ is an open subspace of a rigid space $Y$ over $F$ such that $Y_C$ is
locally algebraizable.
\end{enumerate}
\end{proposition}

For proper $X$ the reason is that Kiehl's definition of properness provides,
for every point of $[X_C]$, an affinoid open subspace $W\subset X_C$ such that
$[W]$ is a neighbourhood of the point, and that smooth affinoid spaces over
$C$ are algebraizable by Elkik's theorem. The proposition is proved at the end
of Section~\ref{sec:global}. We do not know whether every smooth rigid space
over $C$ is locally algebraizable.

\begin{corollary}\label{cor:proper}
Assume Theorem~\textup{L}. Let $X$ be a smooth rigid space over $F$ which is
proper or affinoid, or an open subspace of such a space. Then the conclusion
of Theorem~\textup{\ref{thm:main}} holds for $X$ and every formal model
$\fX_0$ of $X$.
\end{corollary}

Theorem~L concerns ideals on normal models of finite type over $\cO_{\ic K}$.
Given an ideal $I_0$ whose normalized blowing up has logarithmic coordinates
over a region $\{|a|\le x|b|\}$, it provides an ideal $I$ whose normalized
blowing up has logarithmic coordinates everywhere and which is equivalent to
$I_0$ over a smaller region. It is the case of the trivial frame of the
statement \lean{ExtendsEquivalenceOnSector}, which the Lean development
\cite{Res} establishes for all frames on the way to semistable reduction over
discrete valuation rings; the declarations are reproduced in
Appendix~\ref{app:lean}. Theorem~L is not proved here.

The proof of Theorem~\ref{thm:main} has three parts. Over $C$, Theorem~L
becomes a statement about toroidal formal models of algebraizable spaces
(Theorem~\ref{thm:R}, proved in Section~\ref{sec:lean}). The translation uses that on a toroidal scheme the
smallest monomial ideal containing a given ideal is generated by its
logarithmic Taylor coefficients (Section~\ref{sec:hull}). Taking $J=I_0$
in Theorem~L makes the old ideal monomial in norm on the entire new model.
This allows us to glue the models of algebraizable pieces with a single
cutoff ideal along sublevel sets of functions
$\log|\fa|-\log|\fb|$ on $[X]$, which yields a toroidal model
(Section~\ref{sec:global}). A toroidal model is made strictly semistable by
the subdivision theorem of \cite{KKMS}, after a ramified extension if
$F\ne C$ (Section~\ref{sec:sst}). For $F\ne C$ the toroidal model over $\cO_C$
is first descended to a finite extension of $F$.

For smooth quasi-compact rigid spaces over discretely valued fields, Hartl
\cite{Ha03} obtained strictly semistable formal models after a finite
separable extension and an \'etale covering, and Temkin \cite{Te17} proved
altered local uniformization of Berkovich spaces.

This text was drafted with an AI system.

\subsection*{Conventions}
We fix a uniformizer $\vp$ of $K$, the valuation $v$ on $C$ with $v(\vp)=1$,
and $|x|:=e^{-v(x)}$; $\Gamma_F:=v(F^\times)$, so $\Gamma_C=\QQ$, and
$\FF:=\kappa_C$. The letters $L,L',L''$ always denote finite extensions of $K$
inside $\ic K$; they need not be separable. An
\emph{admissible formal $\cO_F$-scheme} is a quasi-compact separated formal
scheme which is locally of the form $\Spf A$ with $A$ flat and topologically
of finite type over $\cO_F$ \cite{BL93}; its special fibre is
$\fY_s:=\fY\otimes_{\cO_F}\kappa_F$. A \emph{model} of a rigid space $Y$ over
$F$ is an admissible formal $\cO_F$-scheme $\fY$ with an isomorphism
$\fY_\eta\cong Y$, and a \emph{morphism of models} is a morphism inducing the
identity on $Y$. For $F\subset F'$ we write
$\fY_{F'}:=\fY\,\widehat\otimes_{\cO_F}\cO_{F'}$. For a flat $\cO_L$-scheme of
finite type $M$ we write $M_{L'}:=M\otimes_{\cO_L}\cO_{L'}$,
$M_{\ic K}:=M\otimes_{\cO_L}\cO_{\ic K}$, and $M_C$ for the $\vp$-adic
completion of $M\otimes_{\cO_L}\cO_C$.

\section{Models, norms and saturation}\label{sec:prelim}

\subsection{Norms of open ideals}
Let $\fY$ be a model of $Y$. The Berkovich space $[Y]$ is a compact Hausdorff
space \cite{Ber90}. We write $\spm\colon[Y]\to|\fY|$ for the
specialization map, which is anti-continuous \cite[\S 1]{Ber94} and surjective
(\cite[Proposition~2.4.4]{Ber90}; recall that $\fY$ is flat). For an open $\fV\subset\fY$
the set $T(\fV):=\spm^{-1}(\fV)=[\fV_\eta]$ is closed. If $z=\spm(w)$, then
$|\cdot|_w$ is defined on $\cO_{\fY,z}$ with values in $[0,1]$, and
$|f|_w=1$ if and only if $f$ is a unit.

An \emph{open ideal} on $\fY$ is an ideal sheaf of finite type containing a
power of $\vp$. Open ideals on an open formal subscheme extend to open ideals
on $\fY$, and a composition of admissible formal blowing ups is an admissible
formal blowing up \cite[\S 2]{BL93}. For an open ideal $\fa$ and $w\in[Y]$ put
$|\fa|_w:=\max_i|f_i|_w$ for generators $f_i$ of $\fa_{\spm(w)}$. The function
$|\fa|\colon[Y]\to(0,1]$ is continuous, $|\fa\fb|=|\fa||\fb|$,
$|\fa+\fb|=\max(|\fa|,|\fb|)$, $|\fa|_w=1$ if and only if
$\fa_{\spm(w)}=\cO_{\fY,\spm(w)}$, and $|\fa\cO_{\fY'}|=|\fa|$ for a morphism of
models $\fY'\to\fY$. Let $\Phi(\fY)$ be the set of functions
$\log|\fa|-\log|\fb|$ on $[Y]$; it is a group containing the constants in
$\ZZ$ and is closed under $\max$ and $\min$.

\subsection{Saturation}
From now on all generic fibres are reduced. A model $\fY$ is \emph{saturated}
if for every open $\fV\subset\fY$ every $f\in\cO(\fV_\eta)$ with $|f|\le1$ on
$T(\fV)$ lies in $\cO_\fY(\fV)$. A \emph{saturation} of $\fY$ is a finite
morphism of models $\fY^\nu\to\fY$ with $\fY^\nu$ saturated; it is unique, and
$\fV^\nu$ is its restriction to an open $\fV\subset\fY$.

\begin{lemma}\label{lem:sat}\leavevmode
\begin{enumerate}[label=\textup{(\roman*)}]
\item If $F=C$, every model has a saturation.
\item A model with reduced special fibre is saturated.
\end{enumerate}
\end{lemma}
\begin{proof}\leavevmode
\begin{enumerate}[label=\textup{(\roman*)}]
\item For an admissible $\cO_C$-algebra $A$ with $A[1/\vp]$ reduced, the ring of
power bounded elements of $A[1/\vp]$ is finite over $A$ by the theorem of
Grauert and Remmert \cite[\S 6.4.1]{BGR}.
\item For $F=C$ see
\cite[Proposition~3.13]{BPR}. Let $F$ be discretely valued with uniformizer
$\vp_F$, $\fY=\Spf A$, and let $f\in A[1/\vp]\setminus A$ satisfy $|f|\le1$ on
$[Y]$. Then $f$ is power bounded, so $\vp_F^{m_0}f^m\in A$ for some $m_0$ and
all $m$. Let $k\ge1$ be minimal with $g:=\vp_F^kf\in A$. Then
$g\notin\vp_FA$ and $g^m\in\vp_FA$ for $m>m_0$, so $A/\vp_FA$ is not reduced.\qedhere
\end{enumerate}
\end{proof}

For an open ideal $\fa$ on $\fB$ let $\nbl_\fB(\fa):=\Bl_\fB(\fa)^\nu$, when
this saturation exists; it restricts to $\nbl_\fV(\fa)$ over an open
$\fV\subset\fB$.

\begin{lemma}\label{lem:nbl}
Let $\fa,\fb$ be open ideals on $\fB$ and $\fV\subset\fB$ open; assume that
the saturated blowing ups below exist.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Let $g\colon\fZ\to\fB$ be a morphism of admissible formal schemes which
is an open immersion on generic fibres, with $\fZ$ saturated and $\fa\cO_\fZ$
invertible. Then $g$ factors uniquely through $\nbl_\fB(\fa)$.
\item If $|\fa|=|\fb|$ on $T(\fV)$, then $\nbl_\fV(\fa)=\nbl_\fV(\fb)$.
\item $\nbl_\fB(\fa\fb)=\nbl_{\nbl_\fB(\fa)}(\fb\cO)$; in particular
$\nbl_\fB(\fa\fb)=\nbl_\fB(\fa)$ if $\fb$ is invertible.
\end{enumerate}
\end{lemma}
\begin{proof}\leavevmode
\begin{enumerate}[label=\textup{(\roman*)}]
\item This follows from the universal property of blowing up and the definition of
saturated.
\item By (i) it suffices to show that $\fb\cO_\fZ$ is invertible if
$\fZ$ is saturated over $\fV$ and $\fa\cO_\fZ$ is invertible. Locally
$\fa\cO_\fZ=(g)$, and for $h\in\fb\cO_\fZ$ we have $|h/g|\le1$ on the tube,
hence $h/g\in\cO_\fZ$. So $\fb\cO_\fZ=g\fc$ with $\fc$ of finite type and
$|\fc|=1$ everywhere, whence $\fc=\cO_\fZ$.
\item If a product of two ideals of
finite type in a local ring is generated by a non-zero-divisor, both are
principal; apply (i) twice.\qedhere
\end{enumerate}
\end{proof}

\subsection{Level sets}
\begin{lemma}\label{lem:level}
Let $\fa,\fb$ be invertible open ideals on $\fY$ with $\fa+\fb$ invertible.
Then $\fY_{\fa\le\fb}:=\{z:\fb_z=(\fa+\fb)_z\}$ and
$\fY_{\fa\ge\fb}:=\{z:\fa_z=(\fa+\fb)_z\}$ are open, cover $\fY$, and have
tubes $\{|\fa|\le|\fb|\}$ and $\{|\fa|\ge|\fb|\}$.
\end{lemma}
\begin{proof}
Let $z=\spm(w)$ and let $\alpha,\beta,g$ generate $\fa_z,\fb_z,(\fa+\fb)_z$.
Then $\alpha=g\alpha'$, $\beta=g\beta'$ and $(\alpha',\beta')$ is the unit
ideal. If $\beta'$ is a unit, $|\beta|_w=|g|_w\ge|\alpha|_w$; otherwise
$\alpha'$ is a unit and $|\beta|_w<|g|_w=|\alpha|_w$.
\end{proof}

Let $a,b$ be invertible open ideals on $\fY$, $\psi:=\log|a|-\log|b|$, and let
$d\ge1$, $k\ge0$ be integers with $\vp^ka^d+b^d$ invertible. Lemma
\ref{lem:level} for $\vp^ka^d$ and $b^d$ gives opens
$\fY_{\psi\le k/d}$, $\fY_{\psi\ge k/d}$ covering $\fY$ with tubes
$\{\psi\le k/d\}$, $\{\psi\ge k/d\}$. We use the same notation on formal
schemes over $\fY$, and put
$\fY_{[c,c']}:=\fY_{\psi\ge c}\cap\fY_{\psi\le c'}$.

\subsection{Finite levels}
Let $\fY$ be an admissible formal $\cO_L$-scheme, or the completion of a flat
$\cO_L$-scheme of finite type. Then $|\fY_C|=\varprojlim_{L'}|\fY_{L'}|$, and
for $z\in\fY_C$ with images $z_{L'}\in\fY_{L'}$ and all $N\ge1$
\begin{equation}\label{eq:colim}
\cO_{\fY_C,z}/\vp^N=\varinjlim_{L'}\cO_{\fY_{L'},z_{L'}}/\vp^N,
\end{equation}
with faithfully flat transition maps. In particular every open ideal on
$\fY_C$ is generated by an open ideal on some $\fY_{L'}$. If $\fY_s$ is
geometrically reduced, then $\fY_C$ is saturated by Lemma \ref{lem:sat}(ii).

\begin{lemma}\label{lem:descent}
Let $U$ be an admissible formal $\cO_L$-scheme, or a flat $\cO_L$-scheme of
finite type, with smooth generic fibre, and let $\fa$ be an open ideal on
$U_C$. Then there are $L'\supset L$ such that $\fa$ is defined on $U_{L'}$,
and a finite morphism $N\to\Bl_{U_{L'}}(\fa)$ which is an isomorphism on
generic fibres, with $N$ flat over $\cO_{L'}$ and $N_s$ geometrically reduced.
For every such $N$ we have $N_C=\nbl_{U_C}(\fa)$, and in the case of schemes
$N_{L''}$ is normal for all $L''\supset L'$.
\end{lemma}
\begin{proof}
The first statement is the reduced fibre theorem \cite{BLR95} (for schemes
\cite[Theorem~2.1']{BLR95}) applied to the blowing up. Then $N_C$ is saturated
and finite over $\Bl_{U_C}(\fa)$. A flat $\cO_{L''}$-scheme of finite type with
normal generic fibre and reduced special fibre is normal.
\end{proof}

\section{Toroidal formal schemes}\label{sec:tor}

\subsection{Polytopal algebras}
A \emph{rational polytope} is the convex hull $\Delta\subset\RR^r$ of a finite
non-empty subset of $\QQ^r$, $r\ge0$. For
$f=\sum_nq_ne^n\in C[e_1^{\pm1},\dots,e_r^{\pm1}]$ and $u\in\RR^r$ put
$v_u(f):=\min_n(v(q_n)+\langle n,u\rangle)$. For a field $E$ with
$K\subset E\subset C$ let
\[
\cO_E[\Delta]:=\{f\in E[e_1^{\pm1},\dots,e_r^{\pm1}]:\ v_u(f)\ge0
\text{ for all }u\in\Delta\},
\]
$T_E(\Delta,s):=\Spec\cO_E[\Delta][y_1,\dots,y_s]$, and for $E=F$ let
$\fT_F(\Delta,s)$ be its $\vp$-adic completion. A \emph{monomial} is an element
$qe^n$ with $q\in E^\times$. The polytope $\Delta$ is \emph{$E$-integral} if
its vertices lie in $v(E^\times)^r$. Put
$a_\Delta(n):=-\min_{u\in\Delta}\langle n,u\rangle$ for $n\in\ZZ^r$.

\begin{lemma}\label{lem:poly}
Let $\Delta\subset\RR^r$ be an $F$-integral rational polytope.
\begin{enumerate}[label=\textup{(\alph*)}]
\item Choose $q_n\in F^\times$ with $v(q_n)=a_\Delta(n)$ and put
$\mu_n:=q_ne^n$. Then $\cO_F[\Delta]=\bigoplus_{n\in\ZZ^r}\cO_F\mu_n$, and
$\mu_n\mu_{n'}$ generates $\cO_F\mu_{n+n'}$ if and only if $n,n'$ lie in a
common cone of the normal fan of $\Delta$. The $\cO_F$-algebra $\cO_F[\Delta]$
is flat, of finite type, integrally closed in $F[e^{\pm1}]$, and its special
fibre is geometrically reduced. For $F\subset F'$ we have
$\cO_F[\Delta]\otimes_{\cO_F}\cO_{F'}=\cO_{F'}[\Delta]$.
\item Let $G$ be a face of $\Delta$. There is a monomial $\mu_G$ of
$\cO_F[\Delta]$ with $v_u(\mu_G)=0$ for $u\in G$ and $v_u(\mu_G)>0$ for
$u\in\Delta\setminus G$, and $\cO_F[G]=\cO_F[\Delta][\mu_G^{-1}]$. If
$\dim G=r'$, then after an automorphism of $\ZZ^r$ we have
$\cO_F[G]=\cO_F[G'][u_1^{\pm1},\dots,u_{r-r'}^{\pm1}]$ with
$G'\subset\RR^{r'}$ a full-dimensional $F$-integral polytope and the $u_i$
monomials.
\item Let $\mu_1',\dots,\mu_h'$ be monomials of $\cO_F[\Delta]$,
$\Delta_i:=\{u\in\Delta:v_u(\mu_i')\le v_u(\mu_j')\text{ for all }j\}$ and
$C_i:=\cO_F[\Delta][\mu_j'/\mu_i']_j$. If $\Delta_i=\emptyset$ then $\vp$ is
a unit of $C_i$. If $\Delta_i$ is non-empty and $F$-integral, then
$\cO_F[\Delta_i]$ is finite over $C_i$ and
$C_i[1/\vp]=\cO_F[\Delta_i][1/\vp]$.
\item Assume that $\Delta$ is full-dimensional. Then $\mu_n$ is a unit only
for $n=0$, and $\fp_\Delta:=\fm_F\oplus\bigoplus_{n\ne0}\cO_F\mu_n$ is a
maximal ideal with residue field $\kappa_F$. There are
$n_1,\dots,n_h\in\ZZ^r\setminus\{0\}$ such that every $\mu_n$ is a unit times
a product $\prod_i\mu_{n_i}^{c_i}$, where $\sum_ic_i\to\infty$ for
$n\to\infty$. There are an interior point $u_0$ of $\Delta$ and $\epsilon>0$
with $v_{u_0}(\mu_n)\ge\epsilon$ for all $n\ne0$.
\end{enumerate}
\end{lemma}
\begin{proof}\leavevmode
\begin{enumerate}[label=\textup{(\alph*)}]
\item The minimum defining $a_\Delta(n)$ is attained at a vertex, so
$a_\Delta(n)\in\Gamma_F$, and $qe^n\in\cO_F[\Delta]$ if and only if
$v(q)\ge a_\Delta(n)$. The function $a_\Delta$ is the support function of
$-\Delta$: it is subadditive, linear on the cones of the normal fan, and
$a_\Delta(n+n')=a_\Delta(n)+a_\Delta(n')$ exactly when $n,n'$ lie in a common
cone.
So $\cO_F[\Delta]$ is generated by the $\mu_n$ for $n$ in Hilbert bases of the
maximal cones. It is the intersection of $F[e^{\pm1}]$ with the valuation
rings of the $v_u$, $u$ a vertex. As $a_\Delta(kn)=k\,a_\Delta(n)$, the element $\mu_n^k$ is a unit
multiple of $\mu_{kn}$, so $\ic\mu_n^{\,k}\ne0$ in the special fibre; ordering
$\ZZ^r$ and taking leading terms we see that there are no nilpotents, over any
extension of $\kappa_F$.
\item Write $G=\Delta\cap\{\ell=0\}$ with $\ell=a+\langle n,\cdot\rangle\ge0$ on
$\Delta$ and $n\in\ZZ^r$; then $a\in\Gamma_F$ because $G$ contains a vertex,
and $\mu_G:=qe^n$ with $v(q)=a$. If $v_u(\mu)\ge0$ on $G$ for a monomial
$\mu$, then $\mu_G^N\mu\in\cO_F[\Delta]$ for $N\gg0$. Let
$N_G\subset\ZZ^r$ be the saturated subgroup of those $n$ for which
$\langle n,\cdot\rangle$ is constant on $G$, of rank $r-r'$, and $N'$ a
complement. For $n\in N_G$ the constant lies in $\Gamma_F$, so there is a
monomial $qe^n$ which is a unit of $\cO_F[G]$; the monomials with exponent in
$N'$ form $\cO_F[G']$ for the image $G'$ of $G$ in
$\operatorname{Hom}(N',\RR)$.
\item Let $\sigma,\sigma_i\subset\RR^{1+r}$ be the cones over
$\{1\}\times\Delta$ and $\{1\}\times\Delta_i$, and $m_j$ the exponent vector
$(v(q),n)$ of $\mu_j'/\mu_i'$. Then $\sigma_i=\sigma\cap\bigcap_j\{m_j\ge0\}$
and $\sigma_i^\vee=\sigma^\vee+\sum_j\RR_{\ge0}m_j$. All cones are rational, so
for every monomial $\mu$ of $\cO_F[\Delta_i]$ some power $\mu^k$ is a unit of
$\cO_F$ times a product of a monomial of $\cO_F[\Delta]$ and of elements
$\mu_j'/\mu_i'$. Hence $\cO_F[\Delta_i]$, which is of finite type by (a), is
integral over $C_i$. If $\sigma_i=0$ the same argument applies to
$\vp^{-1}$.
\item Take for $n_1,\dots,n_h$ the union of Hilbert bases of the maximal cones
of the normal fan, which is complete, and use (a). For an interior point
$u_0$ and $n\ne0$ we have $v_{u_0}(\mu_n)=a_\Delta(n)+\langle n,u_0\rangle>0$;
put $\epsilon:=\min_iv_{u_0}(\mu_{n_i})$.\qedhere
\end{enumerate}
\end{proof}

\subsection{Toroidal formal schemes}
\begin{definition}\label{def:tor}
An admissible formal $\cO_F$-scheme $\fM$ is \emph{toroidal at $z$} if $z$ has
an open neighbourhood $\fV$ with an \'etale morphism
$\fV\to\fT_F(\Delta,s)$, a \emph{chart}, for some $F$-integral rational
polytope $\Delta$ and some $s\ge0$. The set of such points is $\Tor(\fM)$.
Toroidal points and charts $V\to T_L(\Delta,s)$ of flat $\cO_L$-schemes of
finite type are defined in the same way. We put
$\cM:=\cO_\fM\cap(\cO_\fM[1/\vp])^\times$. A function $h$ on $T(\fV)$, for
$\fV\subset\fM$ open, is \emph{monomial} if locally on $\fV$ it is of the form
$\max_i|\alpha_i|$ for finitely many sections $\alpha_i$ of $\cM$. An open
ideal $\fa$ \emph{has monomial norm on $\fV$} if $|\fa|$ is monomial on
$T(\fV)$.
\end{definition}

Products and maxima of monomial functions are monomial, and invertible open
ideals have monomial norm.

\begin{lemma}\label{lem:levels}\leavevmode
\begin{enumerate}[label=\textup{(\alph*)}]
\item Let $\phi\colon\fV\to\fT_F(\Delta,s)$ be a chart and $z\in\fV$. After
shrinking $\fV$ around $z$ there are $L\subset F$, with $L=F$ if $F\ne C$,
such that $\Delta$ is $L$-integral, and an \'etale morphism of schemes
$V\to T_L(\Delta,s)$ whose completed base change to $\cO_F$ is $\phi$.
\item Let $M$ be an admissible formal $\cO_L$-scheme or a flat $\cO_L$-scheme
of finite type, and let $z$ be a point at which $M_C$ is toroidal. Then there
are $L'\supset L$ and a chart on an open neighbourhood of the image of $z$ in
$M_{L'}$.
\end{enumerate}
\end{lemma}
\begin{proof}\leavevmode
\begin{enumerate}[label=\textup{(\alph*)}]
\item \'Etale formal schemes over $\fT_F(\Delta,s)$ correspond to \'etale schemes
over $T_F(\Delta,s)\otimes\cO_F/\vp$, which for $F=C$ is the limit of the
schemes $T_L(\Delta,s)\otimes\cO_L/\vp$ by Lemma \ref{lem:poly}(a). An \'etale
scheme of finite presentation over the limit descends to a finite level, and
lifts Zariski locally to an \'etale scheme over $T_L(\Delta,s)$.
\item Let $\phi$ be a chart of $M_C$ at $z$, to $\fT_C(\Delta,s)$, and let
$\cO:=\cO_{M_C,z}$. Choose $c\in\ic K^\times$ such that all $ce_i$ are
monomials of $\cO_C[\Delta]$, and $N_0$ such that the $\phi^*(ce_i)$ divide
$\vp^{N_0}$ in $\cO$. By \eqref{eq:colim} there are $L'\supset L$, with
$c\in L'$ and $\Delta$ $L'$-integral, and elements $\alpha_i,y_j'$ of
$\cO':=\cO_{M_{L'},z'}$, $z'$ the image of $z$, with
$\alpha_i\equiv\phi^*(ce_i)$ modulo $\vp^{N_0+1}$ and $y_j'\equiv\phi^*y_j$
modulo $\vp$. Since the maps $\cO'/\vp^k\to\cO/\vp^k$ are faithfully flat,
$\alpha_i$ divides $\vp^{N_0}$ in $\cO'$ and $\cO\cap\cO'[1/\vp]=\cO'$. Put
$e_i':=\alpha_i/c$; then $e_i'=\phi^*e_i\cdot\varepsilon_i$ with
$\varepsilon_i\in1+\vp\cO$, and for every monomial $qe^n$ of
$\cO_{L'}[\Delta]$ the element $qe'^n=\phi^*(qe^n)\varepsilon^n$ lies in
$\cO\cap\cO'[1/\vp]=\cO'$. So $(e',y')$ defines a morphism $\phi'$ from a
neighbourhood of $z'$ to $T_{L'}(\Delta,s)$, resp.\ $\fT_{L'}(\Delta,s)$, whose
base change to $\cO_C$ agrees with $\phi$ modulo $\vp$. Hence $\phi'$ is
\'etale modulo $\vp$ at $z'$ by descent, and \'etale at $z'$ because source and
target are flat over $\cO_{L'}$.\qedhere
\end{enumerate}
\end{proof}

\begin{proposition}\label{prop:tor}\leavevmode
\begin{enumerate}[label=\textup{(\roman*)}]
\item A toroidal admissible formal $\cO_F$-scheme $\fM$ has geometrically
reduced special fibre and is saturated, and $\fM_{F'}$ is toroidal for
$F\subset F'$.
\item Let $\phi$ be a chart at $z$, of an admissible formal $\cO_F$-scheme or
of a flat scheme of finite type over $\cO_L$ or $\cO_{\ic K}$. Then every
element of $\cM_z$ is the product of a unit of the local ring at $z$ and the
pullback of a monomial.
\item Let $F=C$, let $\fV\subset\Tor(\fM)$ be open and $\fa$ an open ideal
with monomial norm on $\fV$. Then $\nbl_\fV(\fa)$ is toroidal, and every
monomial function on $T(\fV)$ is monomial with respect to $\nbl_\fV(\fa)$.
\end{enumerate}
\end{proposition}
\begin{proof}\leavevmode
\begin{enumerate}[label=\textup{(\roman*)}]
\item This follows from Lemma \ref{lem:poly}(a) and Lemma \ref{lem:sat}(ii).
\item Consider first a scheme $V$ \'etale over $T:=T_L(\Delta,s)$, where
$\Delta$ may be any rational polytope. Let
$P:=\{(a,n)\in\ZZ\times\ZZ^r:a\,v(\vp_L)+\langle n,u\rangle\ge0\text{ on }
\Delta\}$, a saturated finitely generated monoid with $P^{\mathrm{gp}}=\ZZ^{1+r}$.
Then $\cO_L[\Delta]=\cO_L[P]/(\chi^{(1,0)}-\vp_L)$ via
$\chi^{(a,n)}\mapsto\vp_L^ae^n$, so $T$ is the base change of
$\Spec\ZZ[P][y]\to\Spec\ZZ[\NN]$ along $\Spec\cO_L\to\Spec\ZZ[\NN]$,
$1\mapsto\vp_L$. As $\NN\to P$, $1\mapsto(1,0)$, is injective with torsion free
cokernel on groups, $V$ with the log structure defined by $P$ is log smooth
over $\cO_L$ with its standard log structure \cite[3.5]{Ka89}, hence log
regular \cite[8.2]{Ka94}. Every element of $P$ divides a multiple of $(1,0)$,
so the log structure is trivial exactly on the generic fibre, and it equals
$\cM$ by \cite[11.6]{Ka94}. This proves (ii) for $V$, and for schemes over
$\cO_{\ic K}$, which are defined over some $\cO_L$.

In the formal case let $V$ and $L$ be as in Lemma \ref{lem:levels}(a), and let
$\alpha\beta=\vp^N$ in $\cO_{\fV,z}$. By \eqref{eq:colim} for the completion
of $V$ there are
$L'\subset F$ and $\alpha',\beta'\in\cO_{V_{L'},z'}$ congruent to
$\alpha,\beta$ modulo $\vp^{N+1}$. Then
$\alpha'\beta'=\vp^N(1+\vp\gamma)$, so $\alpha'$ is a unit times a monomial,
and $\alpha=\alpha'+\vp^{N+1}\delta$ is a unit multiple of $\alpha'$ because
$\alpha'$ divides $\vp^N$.
\item Locally $\fV$ has a chart $\phi$ to $\fT_C(\Delta,s)$ and, by (ii),
$|\fa|=\max_i|\phi^*\mu_i'|$ for monomials $\mu_i'$. By Lemma
\ref{lem:nbl}(ii) we may assume that $\fa$ is generated by the
$\phi^*\mu_i'$. Blowing up commutes with the flat base change $\phi$. With the
notation of Lemma \ref{lem:poly}(c), $\fT_C(\Delta_i,s)\times_{\fT_C(\Delta,s)}\fV$
is toroidal, hence saturated, and finite over the $i$-th chart of
$\Bl_\fV(\fa)$ with the same generic fibre; so these formal schemes cover
$\nbl_\fV(\fa)$. The last statement holds because $\cM$ pulls back to $\cM$.\qedhere
\end{enumerate}
\end{proof}

\section{Taylor maps and the monomial hull}\label{sec:hull}

In this section $E$ is $L$ or $\ic K$, $\Delta\subset\RR^r$ is an $E$-integral
rational polytope and $\phi\colon V=\Spec A\to T_E(\Delta,s)$ is \'etale, with
coordinates $e_1,\dots,e_r$, $y_1,\dots,y_s$. Let $X=(X_1,\dots,X_r)$ and
$Z=(Z_1,\dots,Z_s)$ be indeterminates.

\begin{lemma}\label{lem:taylor}
There is a unique ring homomorphism $\tau\colon A\to A[[X,Z]]$ with
$\tau(f)\equiv f$ modulo $(X,Z)$,
\[
\tau(qe^n)=qe^n\textstyle\prod_i(1+X_i)^{n_i}\ \text{ for monomials},\qquad
\tau(y_j)=y_j+Z_j .
\]
It extends uniquely to the local rings of $V$ and to their completions. Let
$\partial^{(d)}(f)$ be the coefficient of $(X,Z)^d$ in $\tau(f)$,
$d\in\NN^{r+s}$. Then:
\begin{enumerate}[label=\textup{(T\arabic*)}]
\item $\partial^{(0)}=\mathrm{id}$, each $\partial^{(d)}$ is additive, and
$\partial^{(d)}(fg)=\sum_{d'+d''=d}\partial^{(d')}(f)\,\partial^{(d'')}(g)$;
\item each $\partial^{(d)}\circ\partial^{(d')}$ is a $\ZZ$-linear combination
of operators $\partial^{(d'')}$;
\item if $z\in V$ and $\alpha\in\cM_z$, then
$\partial^{(d)}(\alpha g)\in\alpha\,\cO_{V,z}$ for all $g\in\cO_{V,z}$ and all
$d$.
\end{enumerate}
\end{lemma}
\begin{proof}
The formulas define a homomorphism on $\cO_E[\Delta][y]$, which lifts uniquely
along the \'etale map to $A$ because $A[[X,Z]]$ is a limit of nilpotent
thickenings of $A$. For (T2) compare the homomorphisms $A\to A[[X,Z,X',Z']]$
given by applying $\tau$ twice and by applying $\tau$ followed by
$X_i\mapsto X_i+X_i'+X_iX_i'$, $Z_j\mapsto Z_j+Z_j'$; they agree on
$\cO_E[\Delta][y]$. For (T3) write $\alpha=\varepsilon\mu$ with a unit
$\varepsilon$ and a monomial $\mu=qe^n$ (Proposition \ref{prop:tor}(ii)); then
$\tau(\alpha g)=\mu\prod(1+X_i)^{n_i}\tau(\varepsilon g)$.
\end{proof}

For an ideal $J$ of $A$, of a local ring of $V$ or of its completion, let
$D(J)$ be the ideal generated by all $\partial^{(d)}(f)$, $f\in J$. By (T1) it
is generated by the $\partial^{(d)}(f_i)$ for generators $f_i$ of $J$; so $D$
commutes with localization, with completion, and with base change to
$E'\supset E$, since the Taylor map of $V\otimes\cO_{E'}$ extends $\tau$. By
(T2), $D(J)$ is stable under all $\partial^{(d)}$.

\begin{lemma}\label{lem:binom}
Let $S\subset\ZZ^r$ be finite and $n_0\in S$. There are finitely many
$m_k\in\NN^r$ and $c_k\in\ZZ$ with
$\sum_kc_k\binom{n}{m_k}=\delta_{n,n_0}$ for all $n\in S$, where
$\binom nm:=\prod_i\binom{n_i}{m_i}$.
\end{lemma}
\begin{proof}
On the integer interval $[a,a+D]$, the functions $\binom{n-a}{j}$,
$0\le j\le D$, form a $\ZZ$-basis of all integer-valued functions:
their evaluation matrix is lower unitriangular. Vandermonde's identity
$\binom{n-a}{j}=\sum_{i=0}^j\binom{-a}{j-i}\binom ni$ expresses them
in the required form. Enclose $S$ in an integer box and multiply the
one-variable indicators of the coordinates of $n_0$.
\end{proof}

\begin{proposition}\label{prop:hull}
Let $E=L$, let $z$ be a point of the special fibre of $V$ and
$J\subset\cO_{V,z}$ an ideal. Then $D(J)$ is generated by elements of $\cM_z$,
and it is contained in every ideal containing $J$ which is generated by
elements of $\cM_z$. In particular $D(J)$ does not depend on the chart.
\end{proposition}
\begin{proof}
An ideal generated by elements of $\cM_z$ is stable under the $\partial^{(d)}$
by (T1) and (T3); this gives the second statement.

\emph{Normal form.} There is a face $G$ of $\Delta$ such that a monomial
$\mu$ is a unit at $z$ if and only if $v_u(\mu)=0$ on $G$. By Lemma
\ref{lem:poly}(b), after shrinking $V$ and an automorphism of $\ZZ^r$, the
chart is a morphism to
$\Spec\cO_L[G'][u_1^{\pm1},\dots,u_{r''}^{\pm1},y_1,\dots,y_s]$ with
$G'\subset\RR^{r'}$ full-dimensional and $L$-integral, $r=r'+r''$, such that
the monomials $\mu_n$, $n\in\ZZ^{r'}\setminus\{0\}$, of $\cO_L[G']$ vanish at
$z$. An automorphism of $\ZZ^r$ with matrix $\Theta$ acts on $X$ by
$1+X_i=\prod_j(1+X_j')^{\Theta_{ij}}$, which does not change $D(J)$. Write
$X=(X',X'')$, so that $\tau(u_i)=u_i(1+X_i'')$.

\emph{Completion.} Let $C_0$ be the local ring of $\cO_L[u^{\pm1},y]$ at the
image of $z$, and $S$ the local ring of the target of the chart at $\phi(z)$,
a localization of $\bigoplus_nC_0\mu_n$ with maximal ideal generated by
$\fm_{C_0}$ and the $\mu_n$, $n\ne0$. By Lemma \ref{lem:poly}(d), every power
of $\fm_S$ contains almost all $\mu_n$, and a product of $j$ of the
$\mu_{n_i}$ with exponent $n$ is $c\mu_n$ with
$v(c)\ge j\epsilon-v_{u_0}(\mu_n)$; hence
$\widehat S=\prod_n\widehat{C_0}\mu_n$. As $\cO_{V,z}$ is essentially \'etale
over $S$,
\[
\widehat\cO_{V,z}=\textstyle\prod_{n\in\ZZ^{r'}}B\mu_n,
\]
with $B$ the finite \'etale local $\widehat{C_0}$-algebra with residue field
$\kappa(z)$. The ring $B$ is regular, and $B/\vp_LB$ is the completed local
ring at $z$ of the closed subscheme $\ic V\subset V$ defined by $\vp_L$ and
the $\mu_n$, $n\ne0$, which is \'etale over $\Spec\kappa_L[u^{\pm1},y]$; so
$\vp_L$ is a prime element of $B$. Let $\fa:=D(J)\widehat\cO_{V,z}$.

\emph{Step A.} Let $\tau'$ be $\tau$ followed by $X''\mapsto0$, $Z\mapsto0$.
It is the identity on $C_0$, hence on $B$. So
$\partial^{(m,0,0)}(\sum_nb_n\mu_n)=\sum_n\binom nmb_n\mu_n$ for
$m\in\NN^{r'}$.

\emph{Step B: if $f=\sum_nb_n\mu_n\in\fa$, then $b_n\mu_n\in\fa$ for all $n$.}
Fix $n_0$ and $N$, let $\Sigma_N$ consist of $n_0$ and the finitely many $n$ with
$\mu_n\notin\fm^N$, where $\fm$ is the maximal ideal of $\widehat\cO_{V,z}$,
and let $m_k,c_k$ be as in Lemma \ref{lem:binom}. Then $\sum_kc_k\partial^{(m_k,0,0)}(f)\in\fa$ differs
from $b_{n_0}\mu_{n_0}$ by an element of $\fm^N$. So
$b_{n_0}\mu_{n_0}\in\bigcap_N(\fa+\fm^N)=\fa$.

\emph{Step C: $\fa_n:=\{b\in B:b\mu_n\in\fa\}$ is zero or generated by a power
of $\vp_L$.} Let $\tau''$ be $\tau$ followed by $X'\mapsto0$. It fixes the
$\mu_n$ and maps $B$ to $B[[X'',Z]]$, so $\fa_n$ is stable under the operators
$\partial^{(0,d'')}$. Let $\rho\colon B/\vp_LB\to\kappa(z)[[X'',Z]]$ be the
reduction of $\tau''$ composed with the residue map. We claim that $\rho$ is
injective. Let $z'$ be the $\kappa(z)$-rational point of
$\ic V_{\kappa(z)}$ defined by $z$. The map
$\widehat\cO_{\ic V,z}\to\widehat\cO_{\ic V_{\kappa(z)},z'}=\kappa(z)[[X'',Z]]$,
with $u_i=u_i(z)(1+X_i'')$ and $y_j=y_j(z)+Z_j$, is faithfully flat, and it
coincides with $\rho$ because both agree on $\kappa_L[u^{\pm1},y]$ and have
the same reduction modulo $(X'',Z)$. Hence for $b'\in B\setminus\vp_LB$ some
$\partial^{(0,d'')}(b')$ is a unit. If $0\ne b=\vp_L^jb'\in\fa_n$ with
$b'\notin\vp_LB$, it follows that $\vp_L^j\in\fa_n$.

\emph{Step D.} Let $\fn\subset\cO_{V,z}$ be generated by the elements
$\vp_L^{j(n)}\mu_n$, for those $n$ with $\fa_n=\vp_L^{j(n)}B\ne0$. By Steps B and C,
$\fa=\fn\widehat\cO_{V,z}$, so $D(J)=\fn$ by faithful flatness.
\end{proof}

\section{Toroidal models over \texorpdfstring{$C$}{C}}\label{sec:global}

In this section $F=C$. The following statement is proved in Section \ref{sec:lean}.

\begin{theorem}\label{thm:R}
Assume Theorem~\textup{L}. Let $U$ be a separated flat $\cO_L$-scheme of finite
type with smooth generic fibre and geometrically reduced special fibre, and
$\fU:=U_C$. Let $a,b$ be invertible open ideals on $\fU$,
$\psi=\log|a|-\log|b|$, and let $d\ge1$, $0\le k'<k$ be integers such that
$\vp^ka^d+b^d$ and $\vp^{k'}a^d+b^d$ are invertible; put $c:=k/d$,
$c':=k'/d$. Let $I_0$ be an open ideal on $\fU$ such that $\nbl_\fU(I_0)$ is
toroidal at every point of $\nbl_\fU(I_0)_{\psi\le c}$. Then there is an open
ideal $I$ on $\fU$ such that
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\nbl_\fU(I)$ is toroidal;
\item $I_0$ has monomial norm on all of $\nbl_\fU(I)$, and $I$ has
monomial norm on $\nbl_\fU(I_0)_{\psi\le c'}$.
\end{enumerate}
\end{theorem}

\begin{lemma}\label{lem:sep}
Let $\fX$ be a model of $X$ and $A,B\subset[X]$ disjoint compact subsets. Then
there is $\varphi\in\Phi(\fX)$ with $\varphi<0$ on $A$ and $\varphi>1$ on $B$.
\end{lemma}
\begin{proof}
$\Phi(\fX)$ separates points: let $w\ne w'$. If $\spm(w),\spm(w')$ lie in a
common affine open $\Spf A_0$, choose $f\in A_0$ with $|f|_w\ne|f|_{w'}$ and
$M$ with $|\vp|^M<\max(|f|_w,|f|_{w'})$, and extend $(f,\vp^M)$ to an open
ideal on $\fX$. Otherwise choose an open $\fV\ni\spm(w)$ not containing
$\spm(w')$ and an open ideal $\fa$ with zero locus $|\fX|\setminus\fV$; then
$|\fa|_w=1>|\fa|_{w'}$. Now for $\alpha\in A$, $\beta\in B$ there is
$\varphi_{\alpha\beta}\in\Phi(\fX)$ with $\varphi_{\alpha\beta}(\alpha)<0$ and
$\varphi_{\alpha\beta}(\beta)>2$, obtained from a separating function by
multiplying with an integer and adding an integer. By compactness, a minimum
of finitely many $\varphi_{\alpha\beta}$ is negative on $A$ and $>2$ at
$\beta$, and a maximum of finitely many of these minima is $>1$ on $B$.
\end{proof}

\begin{lemma}\label{lem:exh}
Let $\fX$ be a model of $X$ and $W_1,\dots,W_m\subset[X]$ compact subsets
whose interiors cover $[X]$. Put $\psi_0=3$. There are
$\psi_1,\dots,\psi_m\in\Phi(\fX)$ such that
\begin{enumerate}[label=\textup{(E\arabic*)}]
\item $\{\psi_j\le2\}\subset\{\psi_{j-1}<0\}\cup W_j$ for $1\le j\le m$;
\item $\psi_m=-1$.
\end{enumerate}
\end{lemma}
\begin{proof}
Choose compact $H_i\subset\Int(W_i)$ covering $[X]$. By Lemma
\ref{lem:sep}, after multiplying by an integer and adding an integer, there
are $h_i\in\Phi(\fX)$ with $h_i<-3m$ on $H_i$ and $h_i>2$ outside $\Int(W_i)$.
For $1\le j<m$ put $\psi_j:=\min_{i\le j}(h_i+3(j-i))$, and put $\psi_m:=-1$.
Let $j<m$ and $\psi_j(w)\le2$, so $h_i(w)+3(j-i)\le2$ for some $i\le j$. If
$i<j$ then $\psi_{j-1}(w)\le h_i(w)+3(j-1-i)\le-1$; if $i=j$ then
$w\in\Int(W_j)$. For $j=m$, every point outside $W_m$ lies in some $H_i$ with
$i<m$, where $\psi_{m-1}\le h_i+3(m-1-i)<0$.
\end{proof}

\begin{theorem}\label{thm:A}
Assume Theorem~\textup{L}. Let $X$ be a locally algebraizable rigid space over
$C$ and $\fX_0$ a model of $X$. Then there are a saturated model $\fX$ of $X$
which is the saturation of an admissible formal blowing up of $\fX_0$, and an
open ideal $\cI$ on $\fX$ such that $\nbl_\fX(\cI)$ is toroidal.
\end{theorem}
\begin{proof}
\emph{Step 0.} By compactness there are algebraizable opens
$W_1,\dots,W_m\subset X$ such that the interiors of the $[W_j]$ cover $[X]$;
write $W_j=((U_j)_C)_\eta$ with $U_j$ as in Definition \ref{def:alg}. By
\cite[Lemma~4.4]{BL93} there is an admissible formal blowing up $\fX$ of
$\fX_0$ with opens $\fW_j$ such that $(\fW_j)_\eta=W_j$. For $j=1,\dots,m$ in
turn we choose a formal scheme which is an admissible formal blowing up both
of $\fW_j$ and of $(U_j)_C$ \cite[Theorem~4.1]{BL93}, extend the centre of the
first blowing up to an open ideal on $\fX$, and replace $\fX$ by its blowing
up along this ideal and all $\fW_i$ by their preimages. An admissible formal
blowing up of $\fX$ restricts to admissible formal blowing ups of the $\fW_i$,
and compositions of admissible formal blowing ups are admissible formal
blowing ups. So in the end every $\fW_j$ is an admissible formal blowing up
of $(U_j)_C$, compatibly with $(\fW_j)_\eta=W_j$.

\emph{Step 1.} Let $\psi_j=\log|a_j|-\log|b_j|$ be as in Lemma \ref{lem:exh}
for $\fX$ and the sets $[W_j]$. Replace $\fX$ by its blowing up along the
product of all $a_j$, $b_j$ and $\vp^ka_j+b_j$ for $k=0,1,2$, and then by
its saturation. These ideals are now invertible. Each $\fW_j$
is the saturation of an admissible formal blowing up of $(U_j)_C$, so by
Lemma \ref{lem:descent} we have $\fW_j=(N_j)_C$ for a separated flat scheme
of finite type $N_j$ over some $\cO_{L'}$, with smooth generic fibre and
geometrically reduced special fibre.

\emph{Step 2.} Put $a_0:=\cO$, $b_0:=\vp^3\cO$, so that $\psi_0=3$, and
$\cI_0:=\cO_\fX$. We construct inductively open ideals $\cI_j$ on $\fX$,
$0\le j\le m$, such that $\nbl(\cI_j)$ is toroidal at every point of
$\nbl(\cI_j)_{\psi_j\le2}$. For $j=0$ this condition is empty, and for $j=m$
it is the assertion of the theorem, because $\psi_m=-1$.

Let $1\le j\le m$ and write $D:=\cI_{j-1}$, $\psi:=\psi_{j-1}$, $a:=a_{j-1}$,
$b:=b_{j-1}$ and $\fB:=\fX_{\psi_j\le2}$. By the induction hypothesis, Theorem
\ref{thm:R} applies to $N_j$, $a$, $b$, $I_0:=D|_{\fW_j}$ and
$(d,k',k)=(1,1,2)$. Let $I$ be an open ideal on $\fX$ extending the resulting
ideal on $\fW_j$, choose $N$ with $\vp^N\in I$ and $n>N$, and put
\[
  H:=Ia^n+b^n,\qquad \cI_j:=DH.
\]
By (E1), $\{\psi_j\le2\}\cap\{\psi\ge0\}\subset[W_j]$, hence
$\fB_{\psi\ge0}\subset\fW_j$. The opens $\fB_{\psi\le0}$, $\fB_{[0,1]}$ and
$\fB_{\psi\ge1}$ cover $\fB$, and we apply Lemma \ref{lem:nbl}(ii),(iii) over
each of them. Over $\fB_{\psi\le0}$ we have $|H|=|b^n|$, so
$\nbl(\cI_j)=\nbl(D)$, which is toroidal there by the induction hypothesis.
Over $\fB_{[0,1]}$ we have $\nbl(\cI_j)=\nbl_{\nbl(D)}(H\cO)$; here $\nbl(D)$
is toroidal by the induction hypothesis, and
$|H|=\max(|I||a|^n,|b|^n)$ is monomial on it by the second half of Theorem
\ref{thm:R}(b). Over $\fB_{\psi\ge1}$ we have
$|I|\,|a|^n/|b|^n\ge e^{n-N}>1$, so $|H|=|Ia^n|$ and
$\nbl(\cI_j)=\nbl_{\nbl(I)}(D\cO)$; here $\nbl(I)$ is toroidal by Theorem
\ref{thm:R}(a), and $D$ has monomial norm on it by the first half of Theorem
\ref{thm:R}(b). In the last two cases $\nbl(\cI_j)$ is toroidal by Proposition
\ref{prop:tor}(iii).
\end{proof}

\begin{remark}
If $X$ itself is algebraizable, a single application of Theorem \ref{thm:R}
suffices. A common admissible formal blowing up of $\fX_0$ and of the model
$U_C$ has a saturation of the form $N_C$ as in Lemma \ref{lem:descent}. On it
take $I_0=a=\cO$, $b=\vp^3\cO$ and $(d,k',k)=(1,1,2)$. Then $\psi=3$, the
hypothesis on $I_0$ is empty, and $\nbl(I)$ is toroidal.
\end{remark}

\begin{proof}[Proof of Proposition \ref{prop:examples}]\leavevmode
\begin{enumerate}[label=\textup{(\alph*)}]
\item The preimage of $[W]$ under the continuous map $[X_C]\to[X]$ is $[W_C]$,
so it suffices to show that a smooth affinoid space over $C$ is algebraizable.
Let $\Spf A$ be an affine model of it. The pair $(\cO_{\ic K},\vp)$ is
Henselian with completion $\cO_C$. By Elkik's theorem
(\cite[Th\'eor\`eme~7 and Remarque~2(c)]{El73}, see \cite[Theorem~1.3]{GZ})
there is a flat $\cO_{\ic K}$-algebra of finite presentation $B_0$ with
$B_0[1/\vp]$ smooth over $\ic K$ and $\widehat{B_0}\cong A$, and $B_0$ is
defined over some $\cO_L$.
\item We may assume $F=C$. By the definition of properness
\cite[\S 9.6.2]{BGR} there are affinoid opens $U_j\subset W_j$ of $X$,
$1\le j\le m$, such that the $U_j$ cover $X$ and $\cO(W_j)$ has affinoid
generators $f_{j1},\dots,f_{jn_j}$ with $|f_{ji}|<1$ on $[U_j]$. Let
$A_j\subset\cO(W_j)$ be the image of $\cO_C\langle T_1,\dots,T_{n_j}\rangle$
under $T_i\mapsto f_{ji}$. As in Step~0 of the proof of Theorem \ref{thm:A}
there is a model $\fX$ of $X$ with opens $\fW_j$ such that $\fW_j$ is an
admissible formal blowing up of $\Spf A_j$, compatibly with
$(\fW_j)_\eta=W_j$. Let $E_j\subset\fW_j$ be the
fibre over the point $T=0$ of $\Spf A_j$. It is proper over $\FF$, hence
closed in $\fX$. So $\spm^{-1}(E_j)$ is open in $[X]$; it is contained in
$[W_j]$ and contains $[U_j]$. Hence \textup{(a)} applies.
\item Let $[W]$ be a neighbourhood in $[Y_C]$ of a point of $[X_C]$, with
$W=(U_C)_\eta$ algebraizable. Then $[W\cap X_C]=[W]\cap[X_C]$ is a
neighbourhood of this point in $[X_C]$. By Raynaud's theorem $W\cap X_C$ is
the generic fibre of an open formal subscheme of an admissible formal blowing
up of $U_C$. The centre of the blowing up and the open subset of its special
fibre are defined over some $\cO_{L'}$, so $W\cap X_C$ is algebraizable.\qedhere
\end{enumerate}
\end{proof}

\section{Theorem L and the proof of Theorem \ref{thm:R}}\label{sec:lean}

\subsection{Theorem L}
Let $\bF$ be a finitely generated field extension of $\ic K$. A \emph{model}
is a separated normal integral scheme $X$, flat and of finite type over
$\cO_{\ic K}$, with function field $\bF$. An \emph{open ideal} on $X$ is an
ideal of finite type containing a power of $\vp$, and $\nbl_X(I)$ is the
normalization of the blowing up of $X$ along $I$.

\begin{definition}\label{def:logcoord}
Let $R$ be the local ring of a model at a point of the special fibre.
\emph{Log coordinates} $\mathbf c$ at $R$ consist of integers $r,c,d\ge0$, a
full-dimensional rational polytope $\Delta\subset\RR^r$ and elements
$e_1,\dots,e_r\in\bF^\times$, $y_1,\dots,y_c,W_1,\dots,W_d\in\bF$ such that:
\begin{enumerate}[label=\textup{(LC\arabic*)}]
\item every non-unit monomial $qe^n$ of $\cO_{\ic K}[\Delta]$ lies in $R$, and
these elements together with $y_1,\dots,y_c$ generate $\fm_R$;
\item $W_1,\dots,W_d\in R$, their residues are algebraically independent over
$\FF$, and $\kappa(R)$ is separable algebraic over
$\FF(\ic W_1,\dots,\ic W_d)$;
\item $r+c+d$ is the transcendence degree of $\bF$ over $\ic K$.
\end{enumerate}
A \emph{log Taylor expansion} for $\mathbf c$ is a homomorphism of
$\ic K$-algebras $\tau_{\mathbf c}\colon\bF\to\bF[[X,Z]]$, in the variables
$X_1,\dots,X_r$, $Z_1,\dots,Z_{c+d}$, with $\tau_{\mathbf c}(f)\equiv f$ modulo
$(X,Z)$ and
\[
\tau_{\mathbf c}(e_i)=e_i(1+X_i),\qquad\tau_{\mathbf c}(y_j)=y_j+Z_j,\qquad
\tau_{\mathbf c}(W_l)=W_l+Z_{c+l}.
\]
\end{definition}

\begin{definition}\label{def:bounds}
For a model $X$ let $\sB(X)$ be the set of pairs $w=(\xi,|\cdot|_w)$, where
$\xi$ is a point of the generic fibre of $X$ and $|\cdot|_w$ is an absolute
value on $\kappa(\xi)$ extending the one of $\ic K$, which has a \emph{centre}
on $X$: a point whose local ring $R\subset\cO_{X,\xi}$ satisfies $|f|_w\le1$
for $f\in R$, with $|f|_w<1$ exactly for $f\in\fm_R$. For
$g\in\bF\setminus\cO_{X,\xi}$ put $|g|_w:=0$. Every $w$ has a unique centre on
every $\nbl_X(I)$. For an open ideal $J$ let $|J|_w:=\max_i|f_i|_w$ for
generators $f_i$ of $J$ at the centre; $\sB(X)$ carries the coarsest topology
for which all functions $|J|$ are continuous. For a power series $\Psi$ with coefficients in $\bF$ let $\|\Psi\|_w$ be the
supremum of the numbers $|g|_w$, $g$ running through the coefficients of
$\Psi$, if these numbers are bounded, and $\|\Psi\|_w:=0$ otherwise. We say
that \emph{$I$ bounds $J$ at $w$} if the local ring $R$ of $\nbl_X(I)$ at the
centre of $w$ admits log coordinates $\mathbf c$ and a log Taylor expansion
$\tau_{\mathbf c}$ such that $\|\tau_{\mathbf c}(f)\|_w\le|J|_w$ for every
$f\in JR$. The ideals $I$ and $J$ are \emph{equivalent at $w$} if
each bounds the other at $w$.
\end{definition}

\begin{thmL}
Let $X$ be a model with smooth generic fibre, let $J,a,b,I_0$ be open ideals
on $X$ and $0<x'<x$ real numbers. Assume:
\begin{itemize}[leftmargin=2.6em]
\item[\textup{(H)}] every $w\in\sB(X)$ with $|a|_w\le x\,|b|_w$ has a
neighbourhood $\Omega\subset\sB(X)$ such that $I_0$ bounds $J$, $a$ and $b$ at
every $w'\in\Omega$.
\end{itemize}
Then there is an open ideal $I$ on $X$ such that:
\begin{itemize}[leftmargin=2.6em]
\item[\textup{(C1)}] $I$ bounds $J$ at every $w\in\sB(X)$;
\item[\textup{(C2)}] every $w\in\sB(X)$ with $|a|_w\le x'\,|b|_w$ has a
neighbourhood $\Omega\subset\sB(X)$ such that $I$ and $I_0$ are equivalent at
every $w'\in\Omega$.
\end{itemize}
\end{thmL}

{\raggedright In \cite{Res} the notions above are \lean{LogCoordinates},
\lean{HasLogTaylorExpansion}, \lean{SeminormPoint}, \lean{gaussNorm} (a
supremum in $\RR$, which is $0$ for an unbounded family),
\lean{ModelBoundsIdealAt} and \lean{PointwiseEquivalent}, and Theorem~L is
\lean{ExtendsEquivalenceOnSector} for the frame on $X$ with trivial grading,
boundary $(\vp)$ and empty presentation chain, for which the stable ideals are
the open ideals. The development treats an arbitrary discrete valuation ring
of residue characteristic $p$ in place of $\cO_K$ and establishes the
statement for all frames (\lean{RelativeExtensionForAllFrames}). For the
trivial frame it is used there only with $J=a=b=I_0=(\vp)$, $x=\tfrac12$,
$x'=\tfrac13$, where the region in \textup{(H)} is empty; here it is needed
with a non-empty region. See Appendix \ref{app:lean}.\par}

\subsection{Log coordinates and charts}
Let $N$ be an integral flat $\cO_L$-scheme of finite type with smooth generic
fibre and geometrically reduced special fibre, such that $N_{\ic K}$ is
integral. Then all $N_{L'}$ are normal and $N_{\ic K}$ is a model; let $\bF$
be its function field. For a local ring $R$ of $N_{\ic K}$ let
$\cM_R:=R\cap R[1/\vp]^\times$.

\begin{lemma}\label{lem:tor-to-log}
Let $x$ be a point of the special fibre of $N_{\ic K}$ with local ring $R$,
and assume that some $N_{L'}$ is toroidal at the image of $x$. Then $R$ admits
log coordinates $\mathbf c$ and a log Taylor expansion $\tau_{\mathbf c}$ with
$\tau_{\mathbf c}(R)\subset R[[X,Z]]$, such that for $\alpha\in\cM_R$ and
$g\in R$ all coefficients of $\tau_{\mathbf c}(\alpha g)$ lie in $\alpha R$.
\end{lemma}
\begin{proof}
A chart of $N_{L'}$ gives by base change an \'etale morphism from a
neighbourhood of $x$ to $T_{\ic K}(\Delta,s)$. As in the proof of Proposition
\ref{prop:hull}, after localizing and an automorphism of $\ZZ^r$ it becomes an
\'etale morphism $\phi$ to
$\Spec\cO_{\ic K}[G'][u_1^{\pm1},\dots,u_{r''}^{\pm1},y_1,\dots,y_s]$ with
$G'\subset\RR^{r'}$ full-dimensional, such that the non-unit monomials of
$\cO_{\ic K}[G']$ vanish at $x$. So $\phi(x)$ is a point $\bar t$ of the
closed subscheme $\Gamma:=\Spec\FF[u^{\pm1},y]$. Choose
$y_1',\dots,y_c'\in\cO_{\ic K}[u^{\pm1},y]$ whose residues form a regular
system of parameters of $\cO_{\Gamma,\bar t}$ and
$W_1,\dots,W_d\in\cO_{\ic K}[u^{\pm1},y]$ whose residues form a separating
transcendence basis of $\kappa(\bar t)$ over $\FF$; then $c+d=r''+s$. Let
$\mathbf c:=(G',e',y',W)$ with $e'$ the coordinates of $\cO_{\ic K}[G']$. Then
\textup{(LC1)}--\textup{(LC3)} hold because $\phi$ is \'etale. Let $\tau$ be
the Taylor map of $\phi$ (Lemma \ref{lem:taylor}), extended to $\bF$, with
variables $(X',X'',Z)$. The series $\tau(y_j')-y_j'$ and $\tau(W_l)-W_l$
involve only $(X'',Z)$, have coefficients in $R$ and no constant term, and
their Jacobian matrix at $0$ is invertible over $R$, since the differentials
of $y',W$ form a basis of the differentials of $\Gamma$ at $\bar t$. Hence
there is an invertible substitution $(X'',Z)=\Phi(Z')$ over $R$ such that
$\tau_{\mathbf c}:=\tau(X',\Phi(Z'))$ is a log Taylor expansion for
$\mathbf c$. The last assertion is \textup{(T3)}.
\end{proof}

\begin{lemma}\label{lem:log-to-tor}
Let $R$ be the local ring of $N_{\ic K}$ at a point $x$ of the special fibre
and $\mathbf c=(\Delta,e,y,W)$ log coordinates at $R$. There is $L_1\supset L$
such that for every $L'\supset L_1$, with $z'$ the image of $x$ in $N_{L'}$
and $R'$ its local ring:
\begin{enumerate}[label=\textup{(\roman*)}]
\item $\Delta$ is $L'$-integral, and there are $h_1,\dots,h_{c+d}\in R'$ such
that $(e,h)$ defines a chart of $N_{L'}$ on a neighbourhood of $z'$, to
$T_{L'}(\Delta,c+d)$;
\item there is exactly one log Taylor expansion $\tau_{\mathbf c}$; it maps
$R$ to $R[[X,Z]]$, and for every ideal $J$ of $R'$ the coefficients of the
series $\tau_{\mathbf c}(f)$, $f\in JR$, generate the ideal $D(J)R$, where $D$
is formed with the chart of \textup{(i)};
\item if $w\in\sB(N_{\ic K})$ has centre $x$ and $f\in R$, then
$\|\tau_{\mathbf c}(f)\|_w$ is the supremum of the numbers $|g|_w\le1$, $g$
running through the coefficients of $\tau_{\mathbf c}(f)$.
\end{enumerate}
\end{lemma}
\begin{proof}
Choose $L_1$ such that $\Delta$ is $L_1$-integral and $e_i,y_j,W_l$ lie in the
function field of $N_{L_1}$, and let $L'\supset L_1$. As $R$ is a localization
of $R'\otimes_{\cO_{L'}}\cO_{\ic K}$, the map $R'\to R$ is faithfully flat and
$R'=R\cap\Frac(R')$. Let $\mu_n$ and $n_1,\dots,n_h$ be as in Lemma
\ref{lem:poly}(d) for $\cO_{L'}[\Delta]$. By \textup{(LC1)} and
\textup{(LC2)}, $\mu_n\in\fm_{R'}$ for $n\ne0$, $y_j\in\fm_{R'}$ and
$W_l\in R'$. So the $e_i$ define a morphism $\phi_0$ from a neighbourhood of
$z'$ to $T:=T_{L'}(\Delta,0)$ which maps $z'$ to the point $o$ given by
$\fp_\Delta$.

Let $\fa:=(\vp_{L'},\mu_{n_1},\dots,\mu_{n_h},y_1,\dots,y_c)R'$. Every non-unit
monomial of $\cO_{\ic K}[\Delta]$ lies in $\fm_{\ic K}$ or is a multiple of
some $\mu_{n_i}$, so $\fm_R=\fa R+\fm_{\ic K}R$ by \textup{(LC1)}. Hence
$R/\fm_R$ is a localization of $(R'/\fa)\otimes_{\kappa_{L'}}\FF$, and
$R'/\fa\to R/\fm_R$ is a flat local homomorphism to a field; this forces
$\fa=\fm_{R'}$.

Let $\ic R:=R'/\fp_\Delta R'$, the local ring at $z'$ of the fibre
$\ic V:=\phi_0^{-1}(o)$, a $\kappa_{L'}$-scheme of finite type. Its maximal
ideal is generated by $y_1,\dots,y_c$. By \textup{(LC2)} and \textup{(LC3)},
$\kappa(z')$ has transcendence degree $d$ over $\kappa_{L'}$ and
$\dim R'=1+r+c$. As $\dim\cO_{T,o}=1+r$, we get $\dim\ic R\ge c$, so $\ic R$
is regular of dimension $c$. Likewise the local ring
$R/(\fp_\Delta R+\fm_{\ic K}R)$ of $\ic V_\FF$ at $x$ has dimension $c$ and
its maximal ideal is generated by $y_1,\dots,y_c$, so it is regular. Therefore
$\ic V$ is smooth over $\kappa_{L'}$ at $z'$, of dimension $c+d$.

Choose $h_1,\dots,h_{c+d}\in R'$ inducing \'etale coordinates of $\ic V$ at
$z'$, and let $S$ be the local ring of $T_{L'}(\Delta,c+d)$ at the image of
$z'$ under $(\phi_0,h)$. Then $\fm_SR'=\fm_{R'}$, the residue field extension
is finite separable, and $\dim S=1+r+c=\dim R'$. The ring $S$ is normal and
excellent, so the finite \'etale local $\widehat S$-algebra $S^\dagger$ with
residue field $\kappa(z')$ is a normal domain. The map
$\widehat S\to\widehat{R'}$ extends to a surjection
$S^\dagger\to\widehat{R'}$, which is an isomorphism because both rings have
the same dimension. So $R'$ is flat and unramified over $S$. This proves
\textup{(i)}.

\textup{(ii)} By base change the chart of \textup{(i)} gives an \'etale
morphism from a neighbourhood of $x$ in $N_{\ic K}$ to
$T_{\ic K}(\Delta,c+d)$; let $\tau\colon R\to R[[X,Z]]$ be its Taylor map,
which extends the Taylor maps at all finite levels. Let $\Theta$ be the square
matrix over $R$ formed by the coefficients of $Z_1,\dots,Z_{c+d}$ in the
series $\tau(y_j)$ and $\tau(W_l)$. Modulo $\fm_R$ it is the Jacobian matrix
of $(y,W)$ with respect to $h$ on the smooth $\FF$-scheme $\ic V_\FF$ at $x$.
It is invertible, since by \textup{(LC1)} and \textup{(LC2)} the $y_j$ form a
regular system of parameters there and the residues of the $W_l$ a separating
transcendence basis of $\kappa(x)$ over $\FF$. So there is a unique
$\Phi\in R[[X,Z']]^{c+d}$ without constant term such that
\[
\tau(y_j)(X,\Phi)=y_j+Z_j',\qquad\tau(W_l)(X,\Phi)=W_l+Z_{c+l}',
\]
and $\Phi$ is invertible in the variables $Z'$. Then
$\tau_{\mathbf c}(f):=\tau(f)(X,\Phi(X,Z'))$, extended to $\bF$, is a log
Taylor expansion for $\mathbf c$. The invertibility of $\Theta$ also shows
that $de_i,dy_j,dW_l$ form a basis of the differentials of $\bF$ over
$\ic K$, so $\bF$ is finite separable over $\ic K(e,y,W)$ and
$\tau_{\mathbf c}$ is unique. An invertible substitution over $R$ does not
change the ideal generated by the coefficients of a family of series.
\textup{(iii)} follows because the coefficients lie in $R$.
\end{proof}

\subsection{Proof of Theorem \ref{thm:R}}
Let $U$, $\fU=U_C$, $a$, $b$, $\psi$, $c'<c$ and $I_0$ be as in the theorem.

\smallskip\noindent\emph{Step 1: reductions.} All $U_{L'}$ are normal.
Replacing $U$ by some $U_{L'}$ we may assume that $a,b,I_0$ are generated by
ideals on $U$ and that the connected components of $U$ remain connected over
$\cO_{\ic K}$. Open ideals on $\fU$ and their saturated blowing ups decompose
according to these components, so we may assume that $U$ is connected. Then
$X:=U_{\ic K}$ is a model with smooth generic fibre.

For an open ideal $J$ on $X$ let $N^J$ be a scheme over some $\cO_{L'}$ as in
Lemma \ref{lem:descent} for $U$ and $J$. Then $N^J$ satisfies the assumptions
of the previous subsection, $N^J_{\ic K}=\nbl_X(J)$ and
$N^J_C=\nbl_\fU(J\cO_\fU)$; in particular the special fibres of $\nbl_X(J)$
and $\nbl_\fU(J\cO_\fU)$ have the same points.

\smallskip\noindent\emph{Step 2: points.} Restricting absolute values to the
coordinate rings of affine opens of $X$ and extending them by continuity to
the completions gives a bijection $\sB(X)\to[\fU_\eta]$. Under it
$|J|_w$ is the norm of the open ideal $J\cO_\fU$ at $w$, and the centre of $w$
on $\nbl_X(J)$ is the point $\spm(w)$ of $\nbl_\fU(J\cO_\fU)$.

\smallskip\noindent\emph{Step 3: hypothesis \textup{(H)}.} Let
$J:=I_0$, choose real numbers $c'<c_1'<c_1<c$ and put $x:=e^{c_1}$,
$x':=e^{c_1'}$. Let $w$ satisfy $|a|_w\le x|b|_w$, that is $\psi(w)\le c_1$.
Then $\Omega:=\{\psi<c\}$ is an open neighbourhood of $w$ in $\sB(X)$. For $w'\in\Omega$
the point $\spm(w')$ of $\nbl_\fU(I_0)$ lies in $\nbl_\fU(I_0)_{\psi\le c}$,
where $\nbl_\fU(I_0)$ is toroidal. By Lemma \ref{lem:levels}(b) and Lemma
\ref{lem:tor-to-log}, the local ring $R$ of $\nbl_X(I_0)$ at the centre of
$w'$ has log coordinates and a log Taylor expansion for which the
coefficients of $\tau_{\mathbf c}(\alpha g)$ lie in $\alpha R$ for
$\alpha\in\cM_R$, $g\in R$. The ideals $JR$, $aR$, $bR$ are generated by
elements of $\cM_R$: $J=I_0$ becomes invertible on its own normalized
blow-up, and $a,b$ are invertible on $\fU$ (use \eqref{eq:colim} and
Nakayama's lemma). Each ideal is open, so a local generator divides a power
of $\vp$. Thus for $\fa\in\{J,a,b\}$ with
$\fa R=\alpha R$ and $f\in\fa R$, the coefficients $g$ of
$\tau_{\mathbf c}(f)$ satisfy $|g|_{w'}\le|\alpha|_{w'}=|\fa|_{w'}$, hence
$\|\tau_{\mathbf c}(f)\|_{w'}\le|\fa|_{w'}$. Thus $I_0$ bounds $J$, $a$ and
$b$ at $w'$.

\smallskip\noindent\emph{Step 4: conclusion \textup{(a)}.} Theorem~L gives an
open ideal $I$ on $X$ with \textup{(C1)} and \textup{(C2)}; we use the same
letter for the open ideal it generates on $\fU$. Let $z$ be a point of
$\nbl_\fU(I)$ and $w$ a point with $\spm(w)=z$. By \textup{(C1)} the local
ring of $\nbl_X(I)$ at $z$ has log coordinates. By Lemma
\ref{lem:log-to-tor}(i), some $N^I_{L'}$ has a chart at the image of $z$, with
an $L'$-integral polytope; its completed base change to $\cO_C$ is a chart of
$\nbl_\fU(I)$ at $z$.

\smallskip\noindent\emph{Step 5: conclusion \textup{(b)}.} Let $z$ be a point
of $\nbl_\fU(I)$. By \textup{(a)} and Lemma
\ref{lem:levels}(b) there are $L'$ and a chart $\phi$ on an affine open
neighbourhood $V$ of the image of $z$ in $N^I_{L'}$. Let
$\fn:=D(I_0\cO_V)$, formed with $\phi$. By Proposition \ref{prop:hull} it is
locally generated by sections of $\cM$, so $|\fn|$ is a monomial function on
$T(V_C)$, and $|\fn|\ge|I_0|$. For any $w\in T(V_C)$ let
$R$ be the local ring of $\nbl_X(I)$ at $\spm(w)$. By \textup{(C1)} with $J=I_0$, $I$
bounds $I_0$ at $w$: there are log coordinates $\mathbf c$ at $R$ and a log
Taylor expansion $\tau$ for $\mathbf c$ with $\|\tau(f)\|_w\le|I_0|_w$ for
$f\in I_0R$. By Lemma \ref{lem:log-to-tor}(ii),(iii), applied to $N^I$, we
have $\tau=\tau_{\mathbf c}$ and $|g|_w\le|I_0|_w$ for all coefficients $g$
of the series $\tau_{\mathbf c}(f)$, $f\in I_0R$, and these coefficients
generate $D(I_0R'')R$ for the local ring $R''$ of some
$N^I_{L''}$, $L''\supset L'$, where $D$ is formed with the chart given by
$\mathbf c$; by Proposition \ref{prop:hull} this ideal does not depend on the
chart, so it is $\fn R$. Hence $|\fn|_w\le|I_0|_w$. Thus $|I_0|=|\fn|$ on the
whole tube $T(V_C)$, and $I_0$ has monomial norm on $\nbl_\fU(I)$.

For the second half of \textup{(b)} let $z$ be a point of
$\nbl_\fU(I_0)_{\psi\le c'}$; it is a toroidal point of $\nbl_\fU(I_0)$
because $c'<c$. By \textup{(C2)}, $I_0$ bounds $I$ at every $w$ with
$\psi(w)\le c'$. The same argument, with $N^{I_0}$ in place of $N^I$ and the
roles of $I$ and $I_0$ interchanged, shows that $I$ has monomial norm on
$\nbl_\fU(I_0)_{\psi\le c'}$. \qed

\section{Strictly semistable models}\label{sec:sst}

Let $\fM$ be a toroidal admissible formal $\cO_F$-scheme with generic fibre
$M$.

\subsection{The polyhedral complex}
For $z\in\fM$ let $\Delta_z$ be the set of homomorphisms of monoids
$u\colon\cM_z/\cO_{\fM,z}^\times\to\RR_{\ge0}$ with $u(\vp)=1$. For
$\alpha\in\cM_z$ let $\ell_\alpha\colon\Delta_z\to\RR$, $u\mapsto u(\alpha)$,
and let $A_z$ be the group of functions generated by the $\ell_\alpha$. For
$w\in[M]$ with $\spm(w)=z$ the homomorphism
$\trop(w)\colon\alpha\mapsto-\log|\alpha|_w$ is a point of $\Delta_z$.

\begin{lemma}\label{lem:cells}
Let $\phi\colon\fV\to\fT_F(\Delta,s)$ be a chart, $z\in\fV$, and $G$ the face
of $\Delta$ such that a monomial $\mu$ is a unit at $z$ if and only if
$v_u(\mu)=0$ on $G$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The map $G\to\Delta_z$, $u\mapsto(\varepsilon\mu\mapsto v_u(\mu))$, is
bijective. Under it the $\ell_\alpha$ are the non-negative functions in
$\Aff_F(G):=\{a+\langle n,\cdot\rangle|_G:a\in\Gamma_F,\ n\in\ZZ^r\}$, and
$A_z=\Aff_F(G)$.
\item If $z'\in\fV$ is a generization of $z$, its face $G'$ is a face of $G$
and $\Delta_{z'}\to\Delta_z$ is the inclusion. Every face of $G$ occurs, and
the generizations of $z$ with a given face have a unique maximal element.
\end{enumerate}
\end{lemma}
\begin{proof}\leavevmode
\begin{enumerate}[label=\textup{(\roman*)}]
\item By Proposition \ref{prop:tor}(ii), $\cM_z/\cO_{\fM,z}^\times$ is the monoid
of monomials modulo those with $v_u(\mu)=0$ on $G$, and by Lemma
\ref{lem:poly}(b) every non-negative function in $\Aff_F(G)$ is the
restriction of $v(\mu)$ for a monomial $\mu$.
\item The locus in the special
fibre of $\fT_F(\Delta,s)$ where the monomials with $v_u(\mu)>0$ somewhere on
$G'$ vanish is, by Lemma \ref{lem:poly}(a), the product of an affine space and
the affine toric variety of the normal cone of $G'$ (on this cone $a_\Delta$
is linear, so the $q_n$ can be chosen multiplicatively there). It is normal,
so its
preimage in $\fV$ is irreducible near $z$, and it contains $z$ if and only if
$G'\subset G$.\qedhere
\end{enumerate}
\end{proof}

Let $\Sigma\subset\fM$ be the finite set of points which are maximal among the
points with the same face in a chart, and let $\Delta(\fM)$ be obtained from
$\bigsqcup_{\xi\in\Sigma}\Delta_\xi$ by identifying $\Delta_{\xi'}$ with a face
of $\Delta_\xi$ whenever $\xi'$ is a generization of $\xi$. By Lemma
\ref{lem:cells} this is a compact polyhedral complex whose cells are the
$\Delta_\xi$, the maps $\trop$ glue to $\trop\colon[M]\to\Delta(\fM)$, and
$A_\xi|_{\Delta_{\xi'}}=A_{\xi'}$. For $L\subset F$ let $A_\xi^L\subset A_\xi$
be the subgroup of functions with values in $\Gamma_L$ at the vertices of
$\Delta_\xi$; if the polytopes of a covering by charts are $L$-integral, then
$A_\xi^L=\Aff_L(G)$ in such a chart, and $\Delta(\fM)$ with the groups
$A_\xi^L$, rescaled by the ramification index $e_L$ of $L/K$, is a compact
polyhedral complex with integral structure in the sense of
\cite[pp.~69--70]{KKMS}.

A function $\varphi\colon\Delta(\fM)\to\RR_{\ge0}$ is \emph{admissible} if on
every cell it is the minimum of finitely many non-negative functions in
$A_\xi$. Let $\cI_\varphi\subset\cO_\fM$ be the ideal whose stalk at $z$ is
generated by the $\alpha\in\cM_z$ with $\ell_\alpha\ge\varphi$ on $\Delta_z$.

\begin{lemma}\label{lem:Iphi}
Let $\varphi$ be admissible.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $\cI_\varphi$ is an open ideal and
$|\cI_\varphi|_w=e^{-\varphi(\trop(w))}$.
\item Assume that the maximal polytopes on which $\varphi$ is affine have
their vertices at points where all functions in the groups $A_\xi$ take
values in $\Gamma_F$. Then $\nbl_\fM(\cI_\varphi)$ exists and is toroidal; its
cells are the faces of these polytopes, with the restrictions of the groups
$A_\xi$.
\end{enumerate}
\end{lemma}
\begin{proof}
Let $z_0\in\fM$. By Lemma \ref{lem:poly}(b) there is a chart
$\fV\to\fT_F(\Delta,s)$ at $z_0$ for which the face of $z_0$ is $\Delta$.
Removing from $\fV$ the closures of the finitely many points of $\Sigma$ which
do not specialize to $z_0$, we may assume that for every $z\in\fV$ the maximal
generization of $z$ with the same face specializes to $z_0$. By Lemma
\ref{lem:cells}(ii) the cell $\Delta_z$ is then the face $G$ of
$\Delta=\Delta_{z_0}$ attached to $z$ by the chart, also as a cell of
$\Delta(\fM)$, so that $\varphi|_{\Delta_z}=\varphi|_G$.

Write $\varphi|_\Delta=\min_iv(\mu_i')$ with monomials $\mu_i'$, let
$S\subset\Delta$ be the finite set of vertices of the maximal polytopes on
which $\varphi$ is affine, and let $\fn$ be the ideal of $\cO_F[\Delta]$
generated by the monomials $\mu$ with $v_u(\mu)\ge\varphi(u)$ for $u\in\Delta$,
equivalently for $u\in S$. It is finitely generated: let
$Q\subset\RR\times\RR^r$ be the rational polyhedron of all $(t,n)$ with
$t+\langle n,s\rangle\ge\varphi(s)$ for $s\in S$; its recession cone is given
by $t+\langle n,u\rangle\ge0$ for $u\in\Delta$. Let $\Lambda:=\Gamma_F$ if
$F\ne C$, and $\Lambda:=\tfrac1e\ZZ$ if $F=C$, where $e\ge1$ is an integer such
that the coordinates of the points of $S$ and the values of $\varphi$ on $S$
lie in $\tfrac1e\ZZ$. By Gordan's lemma, applied to the cone over
$Q\times\{1\}$, the set $Q\cap(\Lambda\times\ZZ^r)$ is generated by finitely
many elements over the monoid of the points of $\Lambda\times\ZZ^r$ in the
recession cone, which are exponents $(v(q),n)$ of monomials of
$\cO_F[\Delta]$. If $F=C$, the smallest $t$ with $(t,n)\in Q$ lies in
$\Lambda$ for every $n\in\ZZ^r$, so every monomial in $\fn$ is an
$\cO_C$-multiple of one with exponent in $\Lambda\times\ZZ^r$.

We have $\cI_\varphi|_\fV=\fn\cO_\fV$: if $z\in\fV$ has face $G$ and
$v(\nu)\ge\varphi$ on $G$ for a monomial $\nu$, then
$v(\nu\mu_G^N)\ge\varphi$ on $\Delta$ for $N\gg0$, and $\mu_G$ is a unit at
$z$. This gives \textup{(i)}. For \textup{(ii)}, the ideals $\fn$ and
$(\mu_1',\dots,\mu_h')$ have the same norm, and the polytopes
$\Delta_i=\{\varphi=v(\mu_i')\}$ are $F$-integral. As in the proof of
Proposition \ref{prop:tor}(iii), Lemma \ref{lem:poly}(c) shows that the formal
schemes $\fT_F(\Delta_i,s)\times_{\fT_F(\Delta,s)}\fV$ cover the saturated
blowing up, and Lemma \ref{lem:cells} identifies the cells.
\end{proof}

\begin{lemma}\label{lem:crit}
Let $z\in\fM$. Assume that $\Delta_z$ is a simplex with vertices
$u_0,\dots,u_j$ and that there are $q\in\Gamma_F$, $q>0$, and
$\ell_0,\dots,\ell_j\in A_z$ with $\ell_i(u_{i'})=q\,\delta_{ii'}$ and
$A_z=\bigoplus_i\ZZ\ell_i+\Gamma_F$, where $q=v(\vp_F)$ for a uniformizer
$\vp_F$ if $F\ne C$. Then $z$ has a neighbourhood as in Definition
\ref{def:sst}.
\end{lemma}
\begin{proof}
Take a chart at $z$ with $\Delta=\Delta_z$. By Lemma \ref{lem:poly}(b),
$\cO_F[\Delta]=\cO_F[G'][u_1^{\pm1},\dots,u_{r-j}^{\pm1}]$ with
$G'\subset\RR^j$ a full-dimensional simplex and
$\Aff_F(G')=\bigoplus_i\ZZ\ell_i+\Gamma_F$. Let $T_i$ be a monomial with
$v(T_i)=\ell_i$. A function $a+\sum_im_i\ell_i$ with $a\in\Gamma_F$ and
$\min_im_i=0$ is non-negative on $G'$ if and only if $a\ge0$. So the $T_i$
generate $\cO_F[G']$, $T_0\cdots T_j=c$ with $v(c)=q$, and comparing
$\cO_F$-bases we get $\cO_F[G']=\cO_F[T_0,\dots,T_j]/(T_0\cdots T_j-c)$.
\end{proof}

\begin{proposition}\label{prop:S}
Let $\fM$ be a toroidal admissible formal $\cO_F$-scheme. There are a finite
extension $F'/F$, with $F'=F$ if $F=C$, and a strictly semistable admissible
formal $\cO_{F'}$-scheme $\fM''$ with a morphism $\fM''\to\fM_{F'}$ which is an
isomorphism on generic fibres.
\end{proposition}
\begin{proof}
Choose $L\subset F$, with $L=F$ if $F\ne C$, such that the polytopes of a
finite covering of $\fM$ by charts are $L$-integral. By
\cite[Ch.~III, Theorem~4.1]{KKMS} applied to $\Delta(\fM)$ with the groups
$A^L_\xi$ there are an integer $\nu\ge1$ and a projective subdivision of
$\Delta(\fM)$ into simplices $\sigma$ such that, for the vertices
$u_0,\dots,u_j$ of $\sigma$, the group
$(A_\xi^L+\tfrac1{e_L\nu}\ZZ)|_\sigma$ has a basis $\ell_0,\dots,\ell_j$ with
$\ell_i(u_{i'})=\tfrac1{e_L\nu}\delta_{ii'}$. Projective means that the
simplices are the maximal domains of affineness of a continuous function $f$
which on every cell is convex and piecewise affine with pieces in
$A_\xi^L\otimes\QQ$.

If $F\ne C$ let $F'/F$ be a totally ramified extension of degree $\nu$, so
that $\Gamma_{F'}=\tfrac1{e_L\nu}\ZZ$; if $F=C$ let $F':=F$. By Proposition
\ref{prop:tor}(i) and Lemma \ref{lem:cells}, $\fM':=\fM_{F'}$ is toroidal with
the same complex and the groups $A_\xi+\Gamma_{F'}$. Choose an integer
$m\ge1$ and $c_0\in\Gamma_{F'}$ such that $\varphi:=c_0-mf$ is non-negative
with affine pieces in these groups. As $\varphi$ is concave on every cell, it
is admissible. The coordinate functions of a chart lie in $A^L_\xi$, so the
vertices of the simplices $\sigma$ satisfy the condition of Lemma
\ref{lem:Iphi}\textup{(ii)}. Hence $\fM'':=\nbl_{\fM'}(\cI_\varphi)$ is
toroidal, its cells are the faces of the simplices $\sigma$, and Lemma
\ref{lem:crit} applies with $q=\tfrac1{e_L\nu}$.
\end{proof}

\begin{proof}[Proof of Theorem \ref{thm:main}]
For $F=C$ this follows from Theorem \ref{thm:A} and Proposition \ref{prop:S}.
Let $F\ne C$, and let $\fX$ and $\cI$ be as in Theorem \ref{thm:A} for $X_C$
and $(\fX_0)_C$. Applying Lemma \ref{lem:descent} twice we find a finite
extension $F_1/F$ and morphisms of models $\fZ\to\fY\to(\fX_0)_{F_1}$ of
$X_{F_1}$ with $\fY_C=\fX$ and $\fZ_C=\nbl_\fX(\cI)$. By Lemma
\ref{lem:levels}(b) and quasi-compactness, $\fZ_{F_2}$ is toroidal for a
finite extension $F_2/F_1$. Apply Proposition \ref{prop:S} to $\fZ_{F_2}$.
\end{proof}

\appendix
\section{The Lean declarations}\label{app:lean}

The following declarations are copied from \cite{Res}. With $P$ the directory
\begin{center}
\path{Resolution/Desingularization/SemistableReduction/LevelModels/LocalUniformization}
\end{center}
they are in the files
\path{P/EquivariantBlowups/EquivariantVarietiesWithBoundary.lean},
\path{P/EquivariantBlowups/PresentationFamilies.lean},
\path{P/EquivariantBlowups/LogBlowupsAndGaussPoints.lean} and
\path{P/Patching/SemistableBlowupOverStrata.lean}. Namespace prefixes are
omitted, long lines are broken, and an indexed supremum is written
\lean{iSup}. Here \lean{k} is the valued field $\ic K$ and \lean{K} the
function field $\bF$.

\begin{Verbatim}[fontsize=\scriptsize]
def polytopeMonoid {r m : ℕ} (vk : Valuation k NNReal) (t : Fin m → Fin r → kˣ) :
    Set (k × (Fin r → ℤ)) :=
  {q | ∀ s, vk (q.1 * ((∏ i, t s i ^ q.2 i : kˣ) : k)) ≤ 1}
def monomialTerm {r : ℕ} (e : Fin r → Kˣ) (q : k × (Fin r → ℤ)) : K :=
  algebraMap k K q.1 * ((∏ i, e i ^ q.2 i : Kˣ) : K)
structure LogCoordinates (R : Subalgebra vk.integer K) (πR : Set K) where
  (r c d m : ℕ)
  e : Fin r → Kˣ
  t : Fin m → Fin r → kˣ
  y : Fin c → K
  W : Fin d → K
  hor : m = 0 → r = 0 ∧ ∀ a : k, algebraMap k K a ∈ R
  sharp : ∀ q ∈ polytopeMonoid vk t, q.1 ≠ 0 →
    (q.1⁻¹, -q.2) ∈ polytopeMonoid vk t → q.2 = 0
  maxl : nonunitsIn R = span R ({f | ∃ q ∈ polytopeMonoid vk t, q.1 ≠ 0 ∧
    (q.1⁻¹, -q.2) ∉ polytopeMonoid vk t ∧ f = monomialTerm e q} ∪ Set.range y)
  res : IsResidueTranscendenceBasis R W
  sep : ∀ f ∈ R, ∃ q : MvPolynomial (Option (Fin d)) k, (∀ n, vk (q.coeff n) ≤ 1) ∧
    MvPolynomial.aeval (fun o => Option.elim o f W) q ∈ nonunitsIn R ∧
    IsUnitIn R (MvPolynomial.aeval (fun o => Option.elim o f W)
      (MvPolynomial.pderiv none q))
  dim : Algebra.trdeg k K = (r + c + d : ℕ)
  bdry : ∃ ϖ : k, ϖ ≠ 0 ∧ vk ϖ < 1 ∧ radical R πR = radical R {algebraMap k K ϖ}

def SeminormPoint.HasCenter (w : SeminormPoint vk K) (R : Subalgebra vk.integer K) :
    Prop := R ≤ w.R ∧ ∀ f ∈ R, w.v f ≤ 1 ∧ (w.v f < 1 ↔ ¬ IsUnitIn R f)
noncomputable def idealNorm (W : ModelSpace vk K) (J : IdealSheaf vk K)
    (w : SeminormPoint vk K) : ℝ :=
  sSup {t | ∃ R ∈ W, w.HasCenter R ∧ ∃ f ∈ J R, t = w.v f}

def IsLogTranslation {R : Subalgebra vk.integer K} {πR : Set K}
    (c : LogCoordinates R πR) (T : K)
    (τ : K → MvPowerSeries (Fin c.r ⊕ Fin c.c ⊕ Fin c.d) K) : Prop :=
  (∀ i, τ (c.e i) = C (c.e i : K) * (1 + C T * X (Sum.inl i))) ∧
  (∀ i, τ (c.y i) = C (c.y i) + C T * X (Sum.inr (Sum.inl i))) ∧
  (∀ i, τ (c.W i) = C (c.W i) + C T * X (Sum.inr (Sum.inr i)))
noncomputable def gaussNorm {σ : Type} (w : SeminormPoint vk K)
    (F : MvPowerSeries σ K) : ℝ := iSup fun d => w.v (coeff d F)
def HasLogTaylorExpansion (π : IdealSheaf vk K) (R : Subalgebra vk.integer K)
    (P : ∀ σ : Type, (K → MvPowerSeries σ K) → Prop) : Prop :=
  ∃ (c : LogCoordinates R (π R))
    (τ : K →ₐ[k] MvPowerSeries (Fin c.r ⊕ Fin c.c ⊕ Fin c.d) K),
    (∀ f, constantCoeff (τ f) = f) ∧ IsLogTranslation c 1 τ ∧ P _ τ

def ModelBoundsIdealAt (F : EquivariantVarietyWithBoundary vk K j)
    (I J : IdealSheaf vk K) (w : SeminormPoint vk K) : Prop :=
  ∃ R ∈ normalizedBlowup F.X I, w.HasCenter R ∧
    HasLogTaylorExpansion (pullback F.X F.π) R fun _ τ =>
      ∀ f ∈ pullback F.X J R, gaussNorm w (τ f) ≤ idealNorm F.X J w
def PointwiseEquivalent (F) (I I' : IdealSheaf vk K) (w) : Prop :=
  ModelBoundsIdealAt F I I' w ∧ ModelBoundsIdealAt F I' I w
def HasNormalizedTubeNeighborhood (F) (P : SeminormPoint vk K → Prop) (w) : Prop :=
  ∃ N, @IsOpen _ F.normTopology N ∧ w ∈ N ∧ ∀ w' ∈ N ∩ F.normalizedTube, P w'
def ExtendsEquivalenceOnSector (F : EquivariantVarietyWithBoundary vk K j)
    (c : PresentationChain F F.X) : Prop :=
  ∀ (J a b I₀ : IdealSheaf vk K) (x' x : ℝ),
    c.IsStableIdeal F.X J → c.IsStableIdeal F.X a → c.IsStableIdeal F.X b →
    c.IsStableIdeal F.X I₀ → 0 < x' → x' < x →
    (∀ w ∈ F.normalizedTube, idealNorm F.X a w ≤ x * idealNorm F.X b w →
      HasNormalizedTubeNeighborhood F (fun w' => ModelBoundsIdealAt F I₀ J w' ∧
        ModelBoundsIdealAt F I₀ a w' ∧ ModelBoundsIdealAt F I₀ b w') w) →
    ∃ I, c.IsStableIdeal F.X I ∧ (∀ w ∈ F.normalizedTube, ModelBoundsIdealAt F I J w) ∧
      ∀ w ∈ F.normalizedTube, idealNorm F.X a w ≤ x' * idealNorm F.X b w →
        HasNormalizedTubeNeighborhood F (PointwiseEquivalent F I I₀) w
\end{Verbatim}
The set \lean{normalizedTube} consists of the seminorm points $w$ with a
centre on \lean{F.X} and \lean{idealNorm F.X F.π w = Real.exp (-1)}. The
trivial frame of a model is constructed in
\path{FormDescent/NormalizedBlowups/ValuativeCriterion.lean}
(\lean{existsTrivialGradingFrameOfVariety}, \lean{trivialPresentationChain}).

\end{document}